\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}
\hypersetup{pdftitle={Constant gluing for iterated Eisenstein polynomials: growth and exact computation},pdfauthor={Robert Barritz},pdfsubject={Candidate preprint, Version 1}}
\title{Constant gluing for iterated Eisenstein polynomials:\\growth and exact computation}
\author{Robert Barritz\\[3pt]\small Prepared with substantive AI assistance}
\date{\small Preprint \textbullet{} Version 1 \textbullet{} 27 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $F\in\mathbb Z_p[X]$ be monic Eisenstein of degree $m\ge2$. We study
the obstruction to lifting pairwise compatible constant residues modulo
$X^B$, $F(X)^B$, and $F(F(X))^B$ in $\mathbb Z_p[[X]]$. This restricted
constant obstruction has at most two nontrivial cyclic factors. We give a
two-column presentation and exact valuation formulas for their exponents
$d_B\le t_B$. Uniformly in the Eisenstein coefficients and the prime,
$d_B=B/m^2+O_m(1+\log_p B)$ and
$t_B=B+O_m(1+\log_p B)$, with explicit bounds. A decaying triangular
coefficient transformation produces a retained reciprocal-tail coefficient
that survives arbitrary scalar elimination; this gives the lower bound
for $d_B$. For rational $F$ in dense binary encoding, we construct a
deterministic algorithm computing both exponents in time polynomial in the
full input length of $(p,B,F)$. Short coefficient windows and centered
factorial ratios avoid expansions of degree proportional to $B$.
For $F=X^3-3X^2+3$ at $p=3$, a finite free change of coordinate identifies
the quotient with constant gluing for powers of
$\Phi_3,\Phi_9,\Phi_{27}$. Exact examples at $B=43$ and $124$ give
$t_B<B$ and $t_B>B$, respectively.
\end{abstract}
\noindent\textbf{Assurance status.}
The general structure, growth, exact-computation and cyclotomic-descent
results are provisional candidate theorems. This paper supplies written
proofs, and exact calculations check selected finite examples and parts
of the implementation. Those calculations do not verify every essential
step of the general arguments. Before the universal claims can be treated
as established, those steps still need comprehensive verification through
suitable mechanical checks or qualified human mathematical examination.
AI systems assisted substantially with proofs, code, exposition and
internal review. The author's documented role is research direction and
editorial decisions; no human mathematical examination, including an
unbriefed specialist reading, is documented. Section~\ref{sec:reproducibility}
and the companion records give the evidence and its limits.

\medskip
\noindent\textbf{Keywords:} Eisenstein polynomial; constant interpolation;
Chinese remainder obstruction; invariant factors; $p$-adic valuation;
binary-input complexity.
\newpage
\setcounter{tocdepth}{1}
\tableofcontents
\bigskip

\section{The quotient and the main results}\label{sec:introduction}

Fix a prime $p$ and normalize $v_p(p)=1$, with $v_p(0)=+\infty$.
Write $R=\mathbb Z_p$, $S=R[[X]]$, and $[h]_{<B}$ for truncation in $X$
to degree less than $B$. Let $F\in R[X]$ be monic of degree $m\ge2$,
with every lower coefficient in $pR$ and $v_p(F(0))=1$. For an integer
$B\ge1$, set
\[
 q_0=X,\qquad q_1=u=F(X),\qquad q_2=v=F(F(X)),\qquad I_i=q_i^B S.
\]
Define two $R$-submodules of $R^3$:
\begin{align*}
 L_{\mathrm{pair}}&=\{(c_0,c_1,c_2):c_i-c_j\in I_i+I_j
                                      \text{ for every }i<j\},\\
 L_{\mathrm{lift}}&=\{(c_0,c_1,c_2):\text{some }f\in S
                              \text{ satisfies }f-c_i\in I_i\ (i=0,1,2)\}.
\end{align*}
We study $G^F_{p,B}=L_{\mathrm{pair}}/L_{\mathrm{lift}}$. The diagonal
constants lift, and the results below show that this is a finite group
of the form
\[
 G^F_{p,B}\simeq R/p^{d_B}R\oplus R/p^{t_B}R,
 \qquad 0\le d_B\le t_B.
\]
A zero exponent denotes the trivial factor. The exponent of the group is
$p^{t_B}$ and its order is $p^{d_B+t_B}$. These are the invariants of
pairwise compatible \emph{constant} data. The full polynomial-residue CRT
cokernel has a different rank and size.

The motivating cubic $F=X^3-3X^2+3$ at $p=3$ already shows why a
two-sided error bound is needed. The exact examples in
Section~\ref{lit:examples} give $t_{43}=42$ and $t_{124}=125$:
the deviation $t_B-B$ can be negative or positive. We therefore seek
uniform bounds on both sides of the leading term, together with an
exact computation of the fluctuations.

The central reduction records the obstruction in two finite coefficient
vectors. A \emph{finite jet} here is simply a truncation $[h]_{<B}$,
represented by its $B$ coefficients. Polynomial CRT over $\mathbb Q_p$
turns integral lifting into an integrality condition on these vectors.
The largest exponent comes from the denominators in the first vector.
The smaller exponent depends on what remains in the second vector after
subtracting an arbitrary scalar multiple of the first. Controlling that
cancellation, uniformly in the coefficients of $F$, is the main difficulty.

For later use set
\begin{equation}\label{intro:NH}
 N=\left\lfloor\frac{B-1}{m}\right\rfloor,\quad
 H=\max_{0\le j\le N}\left\{j-v_p\binom{B+j-1}{j}\right\},
 \quad\Delta=N-H,\quad a=B+H.
\end{equation}

\begin{theorem}[Structure and growth]\label{intro:growth}
For the preceding data, $d_1=0$ and $t_1=1$. For $B\ge2$, put
$C=\lfloor\log_p(2B)\rfloor$. Then
\begin{align}
 B-\left\lfloor\frac{\Delta}{m-1}\right\rfloor
 &\le t_B\le B+\left\lfloor\frac{\Delta}{m}\right\rfloor,
 \qquad 0\le\Delta\le C,\label{intro:tbound}\\
 \frac{B}{m^2}-(m^2-m+4)C-(m+2)
 &\le d_B\le\left\lceil\frac{B}{m^2}\right\rceil+C.
 \label{intro:dbound}
\end{align}
Thus, uniformly in $p$ and the Eisenstein coefficients for fixed degree,
\[
 t_B=B+O_m(1+\log_p B),\qquad
 d_B=B/m^2+O_m(1+\log_p B).
\]
For each fixed $p$ and $m$, $t_B/B\to1$ and $d_B/B\to m^{-2}$.
\end{theorem}

The constant term in the error is retained when $p$ varies: $\log_p B$
alone can approach zero. The constants in \eqref{intro:dbound} are not
claimed optimal. Uniform slopes also do not make exact invariants
independent of the coefficients.

\begin{theorem}[Exact computation]\label{intro:algorithm}
Suppose $p$, $B$, and the dense list of rational coefficients of $F$ are
given in binary, under the promise that $p$ is prime and $F$ satisfies
the preceding Eisenstein hypotheses at $p$. There is a deterministic
algorithm computing the two integers $(d_B,t_B)$ in a number of bit
operations polynomial in the total input length. The intermediate modular coefficients and pivot minors can also be recorded in polynomial space.
\end{theorem}

The implementation takes primality as an input assumption. The input length counts $\log p$, $\log(B+1)$, the degree, and the
numerator and denominator lengths of all coefficients, including encoded
zeros. For fixed rational $F$ and fixed $p$, the cost is consequently
polynomial in $\log(B+1)$. This assertion does not cover sparse encodings
of arbitrarily large degree, nonrational coefficient oracles, or a
variable number of iterates. The output is a pair of exponents; an
expanded interpolating polynomial is not part of the output specification.

Sections~\ref{alg:sec-contacts}--\ref{alg:sec-columns} establish the
two-column reduction and the exact elimination formula.
Section~\ref{alg:sec-growth} bounds the largest factor by weighted
convolutions. The crux in Section~\ref{sec:lower} is to locate a reciprocal
coefficient in a short interval, carry a witness into the retained jet,
and show that every allowed scalar elimination leaves some nonzero
coefficient at controlled valuation. This supplies the smaller-factor
lower bound.

A literal construction of all $B$ coefficients would not prove the
binary-input theorem: $B$ can be exponential in its encoding length.
Section~\ref{comp:section} instead uses the growth bounds to choose a
small precision, then proves that only short coefficient windows can
affect the answer. Complete factorial ratios are evaluated through their
signed $p$-valuations and unit parts, so even the large binomial
coefficients need not be constructed.
\subsection{Relation to prior work}
\label{lit:prior}

The starting example is due to Kadlec \cite[Section~2]{Kadlec2026},
whose self-described AI-generated software record presents the recursion
\(p_0=X\), \(p_{j+1}=\ell+(p_j-\ell)p_j^{\ell-1}\), gives a general
scaled interpolation argument, and records finite Smith computations.
For \(\ell=3\) this is exactly the cubic tower considered below.
The present work treats the compatible constant quotient for arbitrary
monic Eisenstein polynomials. The contributions are its explicit
two-column description, coefficient-uniform growth estimates for both
invariant exponents, and exact computation with the exponent given in binary.

Generalized CRT and its cohomological obstruction are established
background; see Maszczyk \cite[Theorem~2 and Corollary~5]{Maszczyk2009}.
We do not claim the obstruction formulation itself as new.
Mahatab and Sampath \cite[Theorem~2.6]{MS2015} compute the full CRT Smith
form for the unpowered cyclotomic factorization of $X^{p^e}-1$ and
extend the calculation to $X^n-1$ elsewhere in that paper. Their
Theorem~A.3 also gives the resultant determinant for powered factors.
Their constructive Smith vectors can track marked data in the cases
covered there; the powered constant-compatible image studied here
requires an additional calculation.

Over the integers, the positive generator of $(f,g)\cap\mathbb Z$ is
the reduced resultant \cite[Section~1]{LLLS}. Pair contact is its local
counterpart: it is the valuation of a generator of $(f,g)\cap\mathbb Z_p$.
For a nonsingular companion matrix expression, Noferini and Williams
\cite[Theorem~3.8]{NW2024} identify the second-last determinantal divisor
as the content of a scaled inverse. Dividing the determinant by this
divisor gives the largest invariant factor up to a unit. Their swap and
composition theorems \cite[Theorems~3.11 and 3.13]{NW2024} also apply
under their respective hypotheses. The estimates and binary-input compression here require
additional analysis of the specific two-column image.
Their later cyclotomic formula \cite[Theorem~2.4 and Remark~2.6]{NW2026}
requires one side after gcd cancellation to be squarefree.
For \(f=(\Phi_9\Phi_{27})^B\), \(g=\Phi_3^B\), both reduced sides retain
multiplicity \(B\), so neither orientation applies when \(B>1\).

This last observation alone does not exclude indirect applications.
For example, common composition reduces the pair
\((F(X)^B,F(F(X))^B)\) to \((X^B,F(X)^B)\) but retains the powers.
Passing to a filtration by these powers leaves extension data to determine.
Even a full CRT Smith form, without the image of its distinguished
constant vectors, does not determine the subgroup studied here.
The bounded comparison in the supplement's \texttt{LITERATURE\_COMPARISON.txt}
found no derivation
of the stated general growth and compressed-computation theorems from
the inspected results. It is not an exhaustive originality claim.

\section{Contacts, compatible constants, and polynomial lifting}
\label{alg:sec-contacts}

Throughout, $R=\mathbb Z_p$, $S=R[[X]]$, and $v_p(p)=1$, with
$v_p(0)=+\infty$.  For a finite coefficient vector or a polynomial $h$, write
$\operatorname{val}(h)=\min_i v_p(h_i)$.  We use $[h]_{<B}$ for its truncation to degrees
less than $B$.  Let $F\in R[X]$ be monic Eisenstein of degree $m\ge2$, and put
\[
 u=F(X),\qquad v=F(u),\qquad c=F(0),\qquad e=F(c).
\]
Both $c$ and $e$ have valuation one.  Indeed $F(c)\equiv c\pmod{p^2}$, and
$v$ is monic Eisenstein of degree $m^2$.

The diagonal $R(1,1,1)$ lies in $L_{\rm lift}$.  The following calculation
identifies the remaining two compatible directions, and also distinguishes
the present constant problem from unrestricted polynomial-residue CRT.

\begin{lemma}[A contact formula]\label{alg:contact}
Let $f\in R[X]$ be monic Eisenstein of degree $d\ge1$.  For $B\ge1$, set
\[
 H_{d,p}(B)=\max_{0\le j\le\lfloor(B-1)/d\rfloor}
       \left(j-v_p\binom{B+j-1}{j}\right).
\]
Then
\[
 (X^B,f(X)^B)S\cap R=p^{B+H_{d,p}(B)}R.
\]
\end{lemma}

\begin{proof}
In $R[X]/(X^B)$, a constant $a$ belongs to the ideal generated by $f^B$
if and only if $a[f^{-B}]_{<B}$ has integral coefficients.  Write
$f=X^d+pU$, where $U\in R[[X]]$ is an integral unit.  Then
\[
 f^{-B}=p^{-B}U^{-B}\sum_{j\ge0}(-1)^j
       \binom{B+j-1}{j}p^{-j}(X^d/U)^j.
\]
Multiplication by an integral unit preserves the minimum coefficient
valuation in $\mathbb Q_p[X]/(X^B)$, because its inverse is integral.
Substitution of $X^d/U$ preserves the minimum on the indices
$0\le j\le\lfloor(B-1)/d\rfloor$: after division by the smallest power
of $p$, the first nonzero coefficient modulo $p$ has a first nonzero
term in degree $dj$, with unit multiplier.  Higher indices do not enter
the truncation.  Consequently
$\operatorname{val}([f^{-B}]_{<B})=-B-H_{d,p}(B)$, proving the assertion.
\end{proof}

\begin{lemma}[Integral substitution and lifting]\label{alg:flat-lift}
The map $R[[Y]]\longrightarrow S$ defined by $Y\mapsto F(X)$ makes $S$
a free $R[[Y]]$-module with basis $1,X,\ldots,X^{m-1}$.  In particular,
extension followed by contraction preserves every ideal of $R[[Y]]$.
For $q_0=X,q_1=u,q_2=v$, a constant triple has an integral formal-series
lift modulo $q_0^B,q_1^B,q_2^B$ if and only if its reduced polynomial CRT
interpolant over $\mathbb Q_p$ has integral coefficients.
\end{lemma}

\begin{proof}
All substitutions here use the complete maximal-ideal topologies, not
the $X$-adic topology with $p$ treated as a unit.  In
$R[[Y]][[X]]$, the polynomial $F(X)-Y$ is distinguished of degree $m$.
Weierstrass division identifies its quotient with the free
$R[[Y]]$-module on $1,X,\ldots,X^{m-1}$ and, by substituting
$Y=F(X)$, with $S$.  The free module has positive rank and contains the
base ring as its first basis summand, so it is faithfully flat.  More
explicitly, for any ideal $I\subset R[[Y]]$, the first coordinate in
$S/IS\simeq(R[[Y]]/I)^m$ shows $IS\cap R[[Y]]=I$.

The polynomials $X,u,v$ are pairwise relatively prime in $\mathbb Q_p[X]$:
$u,v$ are Eisenstein irreducibles of distinct degrees and have nonzero
constant terms.  Thus polynomial CRT gives a unique interpolant of
degree less than $D=(1+m+m^2)B$.  The product
$P=X^Bu^Bv^B$ is distinguished and monic.  Division by $P$ carries any
$f\in S$ to an integral polynomial of degree less than $D$; it preserves
all three congruences.  To pass from a congruence in $S$ to polynomial
divisibility, divide by the relevant distinguished $q_i^B$; uniqueness
of the remainder gives the same remainder as polynomial division.
The resulting integral polynomial must therefore equal the rational
CRT interpolant.  Conversely an integral CRT interpolant is itself a
lift.  This argument uses polynomial CRT over $\mathbb Q_p[X]$, never
CRT for these ideals in $\mathbb Q_p[[X]]$.
\end{proof}

Put
\begin{equation}\label{alg:NH}
 N=\left\lfloor\frac{B-1}{m}\right\rfloor,\qquad
 H=\max_{0\le j\le N}\left(j-v_p\binom{B+j-1}{j}\right),\qquad
 a=B+H,\qquad \Delta=N-H.
\end{equation}
The contact exponents for the pairs $01,12,02$ are respectively
$a,a,b$, where $b=B+H_{m^2,p}(B)\le a$.
For pair $12$, apply Lemma~\ref{alg:contact} in $R[[Y]]$ and then
Lemma~\ref{alg:flat-lift}; pair $02$ uses the Eisenstein polynomial $v$.
The pair $02$ condition is redundant after the other two conditions.
Hence
\begin{equation}\label{alg:compatible-basis}
 L_{\rm pair}=R(1,1,1)+R(0,p^a,p^a)+R(0,0,p^a).
\end{equation}
In particular $G=L_{\rm pair}/L_{\rm lift}$ is generated by at most two
elements.  The polynomial lifting criterion also makes it a finite
$p$-group, so there are unique $0\le d_B\le t_B$ with
$G\simeq R/p^{d_B}R\oplus R/p^{t_B}R$.

\section{Two columns and exact invariant factors}\label{alg:sec-columns}

The preceding section identifies the compatible constant triples and
reduces liftability to integral polynomial CRT. We now remove the
coefficient coordinates that cannot obstruct integrality. The result is
an image generated by two finite jets, each of degree less than $B$.
Passing from a rational coefficient to its class in $\mathbb Q_p/R$
forgets its integral part; a linear combination of the two columns is
zero precisely when the corresponding compatible data lift integrally.
Thus the invariant factors below measure denominators in this image.

\begin{theorem}[A finite-jet presentation]\label{alg:jet}
Let
\[
 K_0(Y)=[F(Y)^{-B}]_{<B},\qquad M_0(X)=[v(X)^{-B}]_{<B},
\]
and define polynomials of degree less than $B$ by
\begin{align}
 A&=[u^{-B}v^{-B}]_{<B}=[K_0(X)M_0(X)]_{<B},\label{alg:A}\\
 J&=[u^{-B}(v^{-B}-K_0(u))]_{<B}.\label{alg:J}
\end{align}
Then $G$ is isomorphic to the image of the two coefficient columns
$p^a(A,J)$ in $(\mathbb Q_p/R)^B$.  The occurrence of $K_0(u)$ is a
composition of finite polynomials.
\end{theorem}

\begin{proof}
Let $e_0,e_1,e_2$ be the reduced rational polynomial CRT idempotents.
After removing diagonal constants, the compatible basis in
\eqref{alg:compatible-basis} can be replaced by $p^ae_0,p^ae_1$:
$p^a(1-e_0)$ and $p^ae_2=p^a(1-e_0-e_1)$ differ from them by integral
constants and an invertible integral change of two generators.
Both $e_0,e_1$ are divisible by $v^B$.  Write
$e_0=v^BC_0,e_1=v^BD_0$.  Multiplication by an integral monic polynomial
preserves the minimum coefficient valuation; this follows by scaling
to integral primitive polynomials and reducing modulo $p$.  It thus
preserves the coefficient-integrality kernel of every linear combination
of the two columns.

We have $C_0=u^BA$.  Divide $D_0$ by the monic polynomial $u^B$:
\[
 D_0=u^BE+W,\qquad \deg E<B,\quad\deg W<mB.
\]
Since $v=F(u)$ and $v^BD_0\equiv1\pmod{u^B}$, the remainder is
$W=K_0(u)$.  Its degree is less than $mB$, and its inverse identity is
obtained by substituting into the finite congruence
$F(Y)^BK_0(Y)\equiv1\pmod{Y^B}$.  The contact formula shows that
$p^aK_0$ and therefore $p^aW$ are integral.

Monic division gives an invertible integral change of coefficient
coordinates between a polynomial of degree less than $(m+1)B$ and its
quotient and remainder.  In these coordinates the columns are
$p^a(A,0)$ and $p^a(E,W)$.  The remainder coordinates are integral and
may be discarded.  Finally $D_0$ is divisible by $X^B$, so
\[
 E=-[u^{-B}K_0(u)]_{<B}.
\]
Replacing the second column by its sum with the first gives $A+E=J$.
Every step preserved the kernel modulo integral coefficients, proving
the asserted image presentation.
\end{proof}

For an integer-only version set
$k=p^aK_0(X)$, $n=p^aM_0(X)$, and $\ell=[p^aK_0(u)]_{<B}$.
These polynomials are integral; for $n$, use $b\le a$.  The same group
is the image of
\begin{equation}\label{alg:integer-jet}
 (s,t)\longmapsto s[kn]_{<B}+t[k(n-\ell)]_{<B}
 \quad\hbox{in }(R[X]/X^B)/p^a.
\end{equation}
This is a $B$-row presentation of the constant obstruction, not a
presentation of the entire polynomial-residue CRT cokernel.

\begin{lemma}[Strict first-column dominance]\label{alg:dominance}
Set
\begin{equation}\label{alg:QKP}
 Q=uv/p^2,\qquad
 K=-\operatorname{val}([Q^{-B}]_{<B}),\qquad
 \mathcal P=p^{2B}J,\qquad \nu=\operatorname{val}(\mathcal P).
\end{equation}
Then $K\ge0$, $\nu\ge1$ (allowing $\nu=+\infty$), and
\begin{equation}\label{alg:tformula}
 t_B=B+K-H>0.
\end{equation}
The compatible tuple $(0,p^a,p^a)$ has this exact order exponent, and
the order of $(0,0,p^a)$ is strictly smaller.
\end{lemma}

\begin{proof}
Write $c=pc_0$, $U(Y)=(F(Y)-c)/Y$, and $U(c)=pz$; the last equality
uses $m\ge2$ and the Eisenstein conditions.  There are integral
polynomials $V,J_0$ such that
$U(Y)=pz+(Y-c)V(Y)$ and $u-c=XJ_0(X)$.  Hence
\[
 v=p(c_0+zu)+(Xu)J_0V(u).
\]
The first factor $c_0+zu$ is a unit of $S$, since its constant term is
$c_0(1+pz)$.  Thus $p\in(Xu,v)S$, and the binomial expansion gives
\begin{equation}\label{alg:repair-identity}
 p^{2B-1}\in((Xu)^B,v^B)S.
\end{equation}
This supplies an integral lift of $(0,0,p^{2B-1})$.  The polynomial
lifting criterion implies that $p^{2B-1}e_2$ is integral.  Applying the
integral coordinate reductions in Theorem~\ref{alg:jet} shows
$p^{2B-1}J$ integral, or $\nu\ge1$.

On the other hand $e_0=(uv)^BA$, and monic multiplication preserves
coefficient valuation.  Since $A=p^{-2B}[Q^{-B}]_{<B}$ and $Q(0)$ is
a unit, $K\ge0$ and $\operatorname{val}(e_0)=-2B-K$.  The order exponent of
$p^a(1-e_0)$ is therefore $2B+K-a=B+K-H$; it is positive because
$H\le N<B$.  The other compatible basis tuple has order exponent at
most $\max(0,2B-1-a)$, strictly smaller.  The order of the first
generator is consequently the exponent of the whole group.
\end{proof}

The following elementary elimination statement records precisely the
cancellation needed for the smaller factor.  It prevents replacing the
smaller invariant by the denominator of the second column alone.

\begin{proposition}[The smaller factor and a pivot]\label{alg:pivot}
Suppose $\nu<+\infty$, and form the primitive integral vectors
\[
 \mathcal A=p^K[Q^{-B}]_{<B},\qquad
 \mathcal G=p^{-\nu}\mathcal P.
\]
Choose any index $r$ for which $\mathcal A_r$ is a unit, and put
\begin{equation}\label{alg:beta}
 \lambda_0=\mathcal G_r/\mathcal A_r,\qquad
 \beta=\min_i v_p(\mathcal G_i-\lambda_0\mathcal A_i).
\end{equation}
Then $\beta\ge0$, with $+\infty$ permitted, and
\begin{equation}\label{alg:dfull}
 \beta=\sup_{\lambda\in R}
            \min_i v_p(\mathcal G_i-\lambda\mathcal A_i),\qquad
 d_B=\max(0,B-H-\nu-\beta).
\end{equation}
If $\mathcal P=0$, then $d_B=0$.  Equivalently, let
\[
 f=p^N[Q^{-B}]_{<B},\quad \sigma=\operatorname{val}(f)=N-K,\quad
 w=p^{-\nu_0}\mathcal P,\quad s_0=B-H-\nu_0,
\]
where $\nu_0$ is any integer with $\nu\ge\nu_0$, and choose $r$ with
$v_p(f_r)=\sigma$.  With
\[
 \mu=\min_i v_p(f_rw_i-w_rf_i),
\]
one has
\begin{equation}\label{alg:minor-formula}
 t_B=B+\Delta-\sigma,\qquad d_B=\max(0,s_0+\sigma-\mu).
\end{equation}
If every displayed minor vanishes, its minimum is $+\infty$ and $d_B=0$.
\end{proposition}

\begin{proof}
The columns in Theorem~\ref{alg:jet} are
$p^{-t_B}\mathcal A$ and $p^{-s}\mathcal G$, where
$s=B-H-\nu<t_B$ by Lemma~\ref{alg:dominance}.
Integral row operations send $\mathcal A$ to the first unit vector.
An integral column operation subtracts
$p^{t_B-s}\lambda_0$ times the first column from the second.  The
remaining column has zero pivot coordinate and coefficient minimum
$\beta-s$.  Its cyclic image has exponent $\max(0,s-\beta)$; this
is less than $t_B$ and gives \eqref{alg:dfull}.

For the optimality assertion, for every $\lambda\in R$ the identity
\[
 \mathcal A_r(\mathcal G_i-\lambda\mathcal A_i)
 -\mathcal A_i(\mathcal G_r-\lambda\mathcal A_r)
 =\mathcal A_r\mathcal G_i-\mathcal G_r\mathcal A_i
\]
shows that a common valuation exceeding $\beta$ is impossible.
The choice $\lambda_0$ attains $\beta$.  Finally
$f=p^\sigma\mathcal A$ and
$w=p^{\nu-\nu_0}\mathcal G$, so
$\mu=\sigma+\nu-\nu_0+\beta$.  Substitution proves
\eqref{alg:minor-formula}, including the vanishing-column cases.
\end{proof}

\section{Uniform bounds from weighted coefficients}\label{alg:sec-growth}

\begin{theorem}[Largest-factor bounds]\label{alg:largest-bounds}
For all $B\ge1$, the notation \eqref{alg:NH} satisfies
\begin{equation}\label{alg:delta-bounds}
 -\left\lfloor\frac{\Delta}{m-1}\right\rfloor
 \le t_B-B=K-H\le
 \left\lfloor\frac{\Delta}{m}\right\rfloor.
\end{equation}
For $B\ge2$,
\begin{equation}\label{alg:carry-bound}
 0\le\Delta\le v_p\binom{B+N-1}{N}
 \le\left\lfloor\log_p(B+N-1)\right\rfloor
 \le C:=\left\lfloor\log_p(2B)\right\rfloor.
\end{equation}
For $B=1$, $t_1=1$ and $d_1=0$.
\end{theorem}

\begin{proof}
Adjoin $\pi$ with $\pi^m=p$ and normalize $v_\pi(\pi)=1$, so
$v_\pi=m v_p$ on $\mathbb Q_p$.  The polynomial
$U_0(Z)=u(\pi Z)/c$ is integral, of degree $m$, with constant term one.
Put $V_0(Z)=v(\pi Z)/e$.  Write
\[
 F(Y)=Y^m+p\sum_{i=0}^{m-1}f_iY^i,\qquad f_0\in R^\times.
\]
In $F(cU_0)/e$, a term with $1\le i<m$ has coefficient prefactor
of $\pi$-valuation at least $mi$ and degree at most $mi$; the leading
term has prefactor valuation $m(m-1)$ and degree at most $m^2$.
Since $V_0(0)=1$, this proves
\begin{equation}\label{alg:weighted-V}
 v_\pi([Z^h]V_0)\ge\gamma h,\qquad \gamma=(m-1)/m.
\end{equation}
Products preserve this bound, as do integral positive and negative
powers of $V_0$.  For negative powers, expand in $V_0-1$, which has
positive order; every fixed-degree coefficient has a finite expansion.

Replacing $Q$ by its constant-one normalization changes no coefficient
valuation.  Set
\[
 \Phi=(U_0V_0)^{-B},\qquad \Psi=U_0^{-B},\qquad \Gamma=V_0^B.
\]
All three series are integral, and $\Psi=\Phi\Gamma$,
$\Phi=\Psi\Gamma^{-1}$.  Choose $d<B$ at which
$v_p([X^d](u/c)^{-B})=-H$, as supplied by Lemma~\ref{alg:contact}.
Then $e_d:=v_\pi(\Psi_d)=d-mH\ge0$.  The definition of $K$ and
integrality imply
$v_\pi(\Phi_j)\ge\max(0,j-mK)$ for $j<B$.  Every term in
$(\Phi\Gamma)_d$ has valuation at least
\[
 \max(0,j-mK)+\gamma(d-j)\ge\gamma(d-mK).
\]
Thus $e_d\ge\gamma(e_d+m(H-K))$, and
\[
 H-K\le\frac{e_d}{m(m-1)}
       \le\frac{B-1-mH}{m(m-1)}.
\]
Interchanging $\Phi,\Psi$ and using $\Gamma^{-1}$ gives
\[
 K-H\le\frac{B-1-mK}{m(m-1)}.
\]
Writing $B-1=mN+s$, $0\le s<m$, the latter inequality rearranges to
$m^2(K-H)\le m\Delta+s$.  Integer rounding of these two inequalities
gives \eqref{alg:delta-bounds}.  Cancellation in a convolution can only
increase valuation, so no noncancellation assumption is involved.

The index $N$ in the definition of $H$ gives the first upper bound on
$\Delta$.  Legendre's formula writes a binomial valuation as a sum
over powers $p^k$ of terms each in $\{0,1\}$; all terms vanish when
$p^k>B+N-1$.  This proves \eqref{alg:carry-bound}.
At $B=1$, $H=K=0$ and the jet presentation has only one row, giving
$(d_1,t_1)=(0,1)$.
\end{proof}

In particular $\sigma=N-K$ in Proposition~\ref{alg:pivot} is
nonnegative: scaling $X$ by an $m$th root of $p$ makes $Q$ an integral
unit, so $v_p([X^j]Q^{-B})\ge-\lfloor j/m\rfloor$.
The same theorem yields $K\ge N-2C$.  For fixed $p$ and $m$,
$t_B=B+O_m(\log_p B)$ uniformly in the Eisenstein coefficients; with
$p,B$ both varying, the error statement is $O_m(1+\log_p B)$.

\begin{proposition}[Weighted bound for the second direction]
\label{alg:smaller-upper}
Put
\begin{equation}\label{alg:nu0}
 \nu_0=\left\lceil B-\frac Bm-\frac{B-1}{m^2}\right\rceil
       =B-\left\lfloor\frac{B+N}{m}\right\rfloor.
\end{equation}
Then $\nu=\operatorname{val}(\mathcal P)\ge\nu_0$, and
\begin{equation}\label{alg:smaller-upper-bound}
 d_B\le\max\left(0,
       \left\lfloor\frac{(m+1)B-1}{m^2}\right\rfloor-H\right)
       \le\left\lceil\frac B{m^2}\right\rceil+\Delta.
\end{equation}
\end{proposition}

\begin{proof}
The polynomial
\[
 T(Y)=\frac{1-F(Y)^BK_0(Y)}{Y^B}\in\mathbb Q_p[Y]
\]
is well defined by the truncated inverse identity, and
$J=[T(u)/v^B]_{<B}$.  Adjoin now $\varpi$ with $\varpi^{m^2}=p$.
The polynomial $V(Z)=F(\varpi^m Z)/p$ is integral with unit constant
term, and
\[
 p^BK_0(\varpi^m Z)=[V(Z)^{-B}]_{<B},\qquad
 \varpi^{mB}T(\varpi^m Z)
   =Z^{-B}\{1-V(Z)^B[V(Z)^{-B}]_{<B}\}
\]
are integral polynomials.  The second numerator is divisible by $Z^B$.
Moreover $u(\varpi X)/\varpi^m$ is an integral polynomial.  Substituting
it for $Z$ shows that $\varpi^{mB}T(u(\varpi X))$ is integral.
The Eisenstein polynomial $v$ has degree $m^2$, so
$v(\varpi X)/p$ is an integral unit.  It follows that
$p^B\varpi^{mB}J(\varpi X)$ has integral coefficients.  For each $j<B$,
\[
 v_p([X^j]J)\ge-B-\frac Bm-\frac{j}{m^2}.
\]
Multiplication by $p^{2B}$ and integer rounding prove $\nu\ge\nu_0$.
The identity in \eqref{alg:nu0} follows by writing
$B-1=mN+s$, $0\le s<m$.

The smaller invariant cannot exceed the order of the second compatible
generator, or equivalently follows from \eqref{alg:dfull} with
$\beta\ge0$.  Thus
$d_B\le\max(0,B-H-\nu_0)$, the first expression in
\eqref{alg:smaller-upper-bound}.
For the second, write $B=qm^2+s$, $0\le s<m^2$.  The difference
\[
 \left\lfloor\frac{(m+1)B-1}{m^2}\right\rfloor
 -\left\lfloor\frac{B-1}{m}\right\rfloor
\]
equals $q$ when $s=0$ and is at most $q+1$ when $s>0$; in the latter
case substitute $s-1=ma+b$, $0\le a,b<m$ to verify the bound.
Replacing $H$ by $N-\Delta$ proves the claim.
\end{proof}

\section{The lower bound for the smaller invariant}\label{sec:lower}

The difficulty is scalar cancellation. Proposition~\ref{alg:pivot}
expresses the smaller invariant as
$d_B=\max(0,B-H-\nu-\beta)$, where $\nu=\operatorname{val}(\mathcal P)$ and $\beta$ is the best further gain from subtracting
a scalar multiple of the first. A nonzero coefficient of the second
direction alone would bound $\nu$ but would not control $\beta$.
We must show that every allowed scalar leaves a coefficient of controlled valuation.

The proof does this in three steps. Lemma~\ref{low:inverse} locates a
reciprocal coefficient of controlled valuation in a short interval.
Convergent inverse translation forces a witness among the translated
coefficients with indices $j_0,\ldots,N$. The separation estimate
\eqref{low:separation} makes every allowed scalar correction invisible
at the precision detecting that witness. Finally,
\eqref{low:retained} is an integral upper unitriangular change of
coordinates: a nonzero residue in that interval must give a nonzero
coefficient in the retained jet. This controls $\nu+\beta$, which is
exactly the quantity needed for the lower bound.

We retain the notation of the preceding sections and use the normalization
$Q=uv/p^2$, whose constant coefficient is a unit. Multiplication of $Q$ by
a constant unit changes none of the valuations below. Set
\[
 C=\lfloor\log_p(2B)\rfloor,\qquad
 \mathcal P=p^{2B}J,\qquad
 \nu=\min_{d<B}v_p([X^d]\mathcal P),\qquad
 \nu_0=B-\left\lfloor\frac{B+N}{m}\right\rfloor.
\]
The value $\nu=+\infty$ is allowed until a nonzero coefficient is established.
The preceding bounds give
\begin{equation}\label{low:inputs}
 H\le N,\qquad K\ge N-2C,\qquad \nu\ge\nu_0.
\end{equation}
Here and throughout, the valuation of zero is $+\infty$.

\begin{theorem}[Uniform smaller-factor lower bound]\label{low:main}
For every prime $p$, every monic Eisenstein polynomial $F$ of degree $m\ge2$
over $\mathbb Z_p$, and every $B\ge2$,
\begin{equation}\label{low:bound}
 d_B\ge \frac{B}{m^2}-(m^2-m+4)\lfloor\log_p(2B)\rfloor-(m+2).
\end{equation}
The constants are independent of the coefficients of $F$.
\end{theorem}

\subsection{A reciprocal coefficient in a short interval}

Write
\[
 F(Y)=pf_0+G(Y),\qquad f_0\in\mathbb Z_p^\times,
 \quad G(0)=0,\quad G(Y)=Y^m+p g(Y),\quad \deg g<m,
\]
and define
\[
 a_n=[Y^n]F(Y)^{-B},\quad
 U_k=\binom{B+k-1}{k},\quad
 Z_\ell=p^{B+\ell}f_0^{B+\ell}a_{m\ell}.
\]
Adjoining $\pi$ with $\pi^m=p$, the polynomial $F(\pi Y)/p$ is integral
with a unit constant coefficient. Its reciprocal power is integral. Thus
\begin{equation}\label{low:recipweight}
 v_p(a_n)\ge-B-\lfloor n/m\rfloor.
\end{equation}
In particular the sequence $(Z_\ell)_{\ell\ge0}$ is integral.
The purpose of the next change of coordinates is to transfer a known
small binomial valuation to one of these reciprocal coefficients without
assuming that an individual summand avoids cancellation.

Expanding the reciprocal about $pf_0$ gives
\begin{equation}\label{low:transform}
 Z_\ell=\sum_{k\ge\ell}T_{\ell k}(-1)^kU_k,
 \qquad
 T_{\ell k}=p^{\ell-k}f_0^{\ell-k}[Y^{m\ell}]G(Y)^k.
\end{equation}
Each row is finite, since $G$ has positive order, and $T_{\ell\ell}=1$.
For $k>\ell$, a monomial contributing to degree $m\ell$ has degree deficit
$m(k-\ell)$ from the product of the leading terms. Each nonleading factor
contributes at most $m-1$ to this deficit and supplies a factor of $p$.
Consequently
\begin{equation}\label{low:decay}
 v_p(T_{\ell k})\ge
 \left\lceil\frac{m(k-\ell)}{m-1}\right\rceil-(k-\ell)
 =\left\lceil\frac{k-\ell}{m-1}\right\rceil.
\end{equation}

\begin{lemma}[Detection in a short interval]\label{low:inverse}
The matrix $T$ defines an invertible operator on the space of bounded
integral sequences, with the supremum $p$-adic norm. Its inverse is upper
unitriangular and satisfies the decay bound \eqref{low:decay} off the
diagonal. In particular, if $v_p(U_{\ell_0})\le C$, there is an index
\begin{equation}\label{low:band}
 \ell_0\le\ell\le\ell_0+(m-1)C
 \quad\hbox{with}\quad v_p(Z_\ell)\le C.
\end{equation}
\end{lemma}

\begin{proof}
Put $T=I+D$. Each entry of $D$ is divisible by $p$, so its operator norm
on this complete sequence space is at most $p^{-1}$. The series
$I-D+D^2-\cdots$ therefore converges in operator norm and is an inverse.
For fixed $\ell<k$, its entry is a finite sum over increasing index paths
from $\ell$ to $k$. The valuations along each path add, giving at least
$\lceil(k-\ell)/(m-1)\rceil$. This proves the asserted entry bound and
also convergence of the inverse row applied to any bounded integral
sequence. If \eqref{low:band} failed, every term of the inverse formula
for $(-1)^{\ell_0}U_{\ell_0}$ would lie in $p^{C+1}\mathbb Z_p$: those
inside the displayed interval by assumption, and those outside by the
decay estimate. This contradicts $v_p(U_{\ell_0})\le C$.
\end{proof}

\subsection{Convergent translation of the reciprocal tail}

Put $S_0(X)=G(X)/p$; the subscript distinguishes this series from the
ambient ring $S$. The exact second direction can be written as
\[
 J=\left[u^{-B}\bigl(v^{-B}-K_0(u)\bigr)\right]_{<B},
 \qquad K_0(Y)=\sum_{n<B}a_nY^n.
\]
Define the integer-valued nondecreasing function
\begin{equation}\label{low:phi}
 \phi(j)=B+j-\left\lfloor\frac{B+j}{m}\right\rfloor,
 \qquad \phi(j+m)=\phi(j)+m-1.
\end{equation}
It satisfies the useful rounding identity
\begin{equation}\label{low:round}
 \phi(N)=\nu_0+N.
\end{equation}
Let $b_j=p^{2B+j}a_{B+j}$. Equation \eqref{low:recipweight} yields
$v_p(b_j)\ge\phi(j)$, which grows linearly with $j$.

The substitution of the inverse tail at $u$ is legitimate coefficient by
coefficient. Indeed
\[
 v_p([X^d]a_{B+j}u^j)
 \ge -B-\left\lfloor\frac{B+j}{m}\right\rfloor
       +j-\lfloor d/m\rfloor\longrightarrow+\infty.
\]
The bound on $[X^d]u^j$ follows because each factor contributing a
nonleading term has valuation at least one, while at most
$\lfloor d/m\rfloor$ factors can contribute the leading monomial.
Multiplication by $F(u)^B$ identifies the convergent substituted inverse
with $v^{-B}$. Thus
\begin{equation}\label{low:tail}
 \mathcal P=\left[\sum_{j\ge0}b_j(f_0+S_0)^j\right]_{<B}
            =\left[\sum_{i\ge0}P_i S_0^i\right]_{<B},
 \quad
 P_i=\sum_{j\ge i}\binom ji f_0^{j-i}b_j.
\end{equation}
Both the translation and its inverse converge, and
\begin{equation}\label{low:translation}
 v_p(P_i)\ge\phi(i),\qquad
 b_j=\sum_{i\ge j}\binom ij(-f_0)^{i-j}P_i.
\end{equation}
To justify the inverse identity, reduce the coefficient sequences modulo
any fixed $p$-power. The lower bounds tending to infinity leave only
finitely many coefficients, and the two maps become ordinary polynomial
translations by $f_0$ and $-f_0$. Taking inverse limits proves the identity
above. Thus cancellation may occur in the forward translation, but the
inverse formula prevents an entire sufficiently long interval of witnesses
from disappearing. No unrestricted formal substitution at a nonzero
constant is being used.

As a series in $S_0$,
\[
 Q=(f_0+S_0)\frac{F(p(f_0+S_0))}{p}
\]
is an integral unit. Write
\begin{equation}\label{low:firstseries}
 Q^{-B}=\sum_{k\ge0}A_k S_0^k,\qquad A_k\in\mathbb Z_p.
\end{equation}

\subsection{A retained coefficient protected from cancellation}

We now choose an interval ending at $N$, so that its indices correspond
to retained degrees $mj<B$. The margin $D$ below has two jobs: it leaves
room for the interval supplied by Lemma~\ref{low:inverse}, and it places
that interval far enough below $N$ to separate the witness from every
scalar correction.

Define
\begin{equation}\label{low:parameters}
 D=m(m+2)C+3m,\qquad j_0=N-D.
\end{equation}
First suppose $j_0\ge0$, and put
\[
 \ell_0=\left\lceil\frac{B+j_0}{m}\right\rceil,
 \quad\ell_1=\ell_0+(m-1)C,\quad J_*=m\ell_1-B,
 \quad M=\phi(J_*)+C=(m-1)\ell_1+C.
\]
\paragraph{Locate a witness before translation.}
Since $0\le j_0\le N$, one has $\ell_0\le B$. The factorial valuation
formula, or the base-$p$ carry interpretation, gives
\[
 v_p(U_{\ell_0})\le\lfloor\log_p(B+\ell_0-1)\rfloor\le C.
\]
Lemma~\ref{low:inverse} supplies $\ell\in[\ell_0,\ell_1]$ with
$v_p(Z_\ell)\le C$. For $j=m\ell-B$, this means
\begin{equation}\label{low:bwitness}
 j_0\le j\le J_*,\qquad
 v_p(b_j)=(m-1)\ell+v_p(Z_\ell)\le M.
\end{equation}
The definition of $D$ gives
\[
 J_*\le j_0+m-1+m(m-1)C=N-m(3C+2)-1.
\]
Monotonicity and \eqref{low:phi} therefore imply
\[
 \phi(N)-\phi(J_*)\ge(m-1)(3C+2)\ge3C+2.
\]
Together with $K\ge N-2C$ and $\phi(N)=\nu_0+N$, this proves
\begin{equation}\label{low:separation}
 M\le\phi(N)-2C-2<\nu_0+K\le\nu+K,
 \qquad \phi(k)>M\quad(k>N).
\end{equation}
The first strict inequality will exclude scalar cancellation. The second
will exclude indices beyond the retained interval.

\paragraph{Bring the witness into the retained interval.}
Take the $j$ supplied by \eqref{low:bwitness} and apply the inverse
translation in \eqref{low:translation}. Its coefficients
$\binom ij(-f_0)^{i-j}$ are integral. If every $P_i$ with
$j_0\le i\le N$ were divisible by $p^{M+1}$, then every term of that
inverse formula would be divisible by $p^{M+1}$: indices $i<j_0$ do not
occur because $i\ge j\ge j_0$, and indices $i>N$ satisfy
$v_p(P_i)\ge\phi(i)>M$. The convergent sum would then give
$v_p(b_j)>M$, contradicting \eqref{low:bwitness}. Therefore some
$P_i$ with $j_0\le i\le N$ has valuation at most $M$.

\paragraph{Transfer a surviving residue to a retained coefficient.}
First consider any $c\in\mathbb Q_p$ with $v_p(c)>M$, including $c=0$,
and put $D_k=P_k-cA_k$. Since every $A_k$ is integral,
$D_k\equiv P_k\pmod{p^{M+1}}$. Thus the vector
$(D_{j_0},\ldots,D_N)$ is nonzero modulo $p^{M+1}$, while all $D_k$
with $k>N$ vanish modulo that power. For $j_0\le j\le N$,
\begin{equation}\label{low:retained}
 p^j[X^{mj}]\sum_{k\ge0}D_kS_0^k
 =D_j+\sum_{k>j}p^{j-k}[X^{mj}]G(X)^k D_k.
\end{equation}
The sum is finite because $G$ has positive order. For $k<j$,
$\deg(G^k)=mk<mj$, and the $k=j$ term has coefficient one because $G$
is monic. For $k>j$, the degree-deficit argument of
\eqref{low:decay} gives
\[
 v_p\bigl(p^{j-k}[X^{mj}]G^k\bigr)
 \ge\left\lceil\frac{k-j}{m-1}\right\rceil\ge1.
\]
In particular the coordinate change is integral. After reduction modulo
$p^{M+1}$, terms with $k>N$ disappear, and the rows and columns indexed
by $j_0,\ldots,N$ form a finite upper unitriangular matrix. Its inverse
is integral, so it cannot send a nonzero input vector to zero. Some
left side of \eqref{low:retained} consequently has valuation at most
$M$. Removing its factor $p^j$, and using $mj\le mN<B$, gives a
coefficient retained in the jet with
\begin{equation}\label{low:protected}
 v_p\bigl([X^{mj}](\mathcal P-cQ^{-B})\bigr)
 \le M-j\le M-j_0.
\end{equation}

\paragraph{Apply the same threshold to every scalar elimination.}
At $c=0$, \eqref{low:protected} first proves that $\nu$ is finite, so the
primitive second vector is defined. Let
\[
 \mathcal A=p^K[Q^{-B}]_{<B},\qquad
 \mathcal G=p^{-\nu}\mathcal P
\]
be the two primitive integral vectors. For any $\lambda\in\mathbb Z_p$,
\[
 \mathcal G-\lambda\mathcal A
 =p^{-\nu}[\mathcal P-cQ^{-B}]_{<B},\qquad
 c=\lambda p^{\nu+K}.
\]
For every $\lambda\in\mathbb Z_p$, the first inequality in
\eqref{low:separation} gives $v_p(c)\ge\nu+K>M$, with the usual
interpretation for $\lambda=0$. Thus \eqref{low:protected} applies to
\emph{every} allowed elimination, not only to the uncorrected second
column. Explicitly,
\[
 \min_{d<B}v_p\bigl((\mathcal G-\lambda\mathcal A)_d\bigr)
 \le M-j_0-\nu\qquad\text{for every }\lambda\in\mathbb Z_p.
\]
The bound is independent of $\lambda$, so taking the supremum in
\eqref{alg:dfull} gives $\beta\le M-j_0-\nu$.
The smaller-invariant formula
$d_B=\max(0,B-H-\nu-\beta)$ now gives the useful stronger bound
\begin{equation}\label{low:parambound}
 d_B\ge\max(0,B-H-M+j_0)\qquad(j_0\ge0).
\end{equation}

\subsection{Simplification and the remaining values of \texorpdfstring{$B$}{B}}

Since
\[
 M\le\frac{m-1}{m}(B+j_0)
       +\frac{(m-1)^2}{m}+((m-1)^2+1)C,
\]
substitution of $j_0=N-D$, $H\le N$, and $N\le(B-1)/m$ into
\eqref{low:parambound} yields
\[
 d_B\ge \frac{B}{m^2}-(m^2-m+4)C
                  -\left(m+1+\frac1{m^2}\right).
\]
This implies \eqref{low:bound}. If $j_0<0$, then $N\le D-1$ and
$B\le m(N+1)\le mD$, so $B/m^2\le(m+2)C+3$. The right side of
\eqref{low:bound} is consequently at most
$-(m^2-2m+2)C+1-m<0$ and follows from $d_B\ge0$.
This proves Theorem~\ref{low:main} for all $B\ge2$.

Combining this lower bound with the preceding upper bound gives
\begin{equation}\label{low:twosided}
 \frac{B}{m^2}-(m^2-m+4)C-(m+2)
 \le d_B\le\left\lceil\frac{B}{m^2}\right\rceil+C.
\end{equation}
For fixed $p$ and $m$, $d_B/B\to m^{-2}$, uniformly in the Eisenstein
coefficients. When $p$ varies as well, the correct uniform error statement
is $O_m(1+\log_p B)$: the constant term must be retained when $p>B$.
No coefficient-independence of the exact invariants is asserted.

\section{Exact computation in dense binary input}
\label{comp:section}

The coefficients in the preceding algebraic results may lie in
$\mathbb Z_p$. An algorithm requires a finite input model. In this section
$F\in\mathbb Q[X]\cap\mathbb Z_p[X]$ is given by its complete list of rational
coefficients in binary, including zero entries. The input also contains $p$
and $B$ in binary and is promised to satisfy the prime and Eisenstein
hypotheses. All coefficient calculations below use ascending degree order.
The output consists of the two integer exponents. This distinction matters:
the numerical value of $B$ can be exponential in the length of its binary
encoding, so constructing all $B$ coefficients of an interpolating
polynomial would not establish the complexity claimed here.

\begin{theorem}[Uniform exact computation]\label{comp:main}
There is a deterministic algorithm that computes $(d_B,t_B)$ in a number
of bit operations polynomial in the total dense binary input length of
$(p,B,F)$. The algorithm can record its modular column coefficients and pivot minors in polynomial space. In particular, for fixed $p$ and $F$
the running time is polynomial in $\log(B+1)$.
\end{theorem}

The algorithm retains short coefficient intervals near degree $B$, computes
their entries modulo a sufficient power of $p$, and reads the invariant
exponents from a pivot and its minors. Two points need proof. First, discarded
coefficients and expansion tails must vanish at the chosen final precision.
Second, cancellation may make every computed minor zero; one must still know
the exact answer. The lower bound from Section~\ref{sec:lower} resolves
the second problem: it bounds the precision needed to distinguish a positive
smaller exponent from zero. Short factorial ratios then avoid constructing
the enormous binomial coefficients that appear in the formulas.

The case $B=1$ returns $(0,1)$ directly; assume $B\ge2$ below. Write
\[
 u=F(X),\quad v=F(u),\quad Q=\frac{uv}{u(0)v(0)},\quad
 N=\left\lfloor\frac{B-1}{m}\right\rfloor,\quad
 U_j=\binom{B+j-1}{j}.
\]
Recall $H=\max_{0\le j\le N}(j-v_p(U_j))$, $\Delta=N-H$, and put
\[
 C=\lfloor\log_p(2B)\rfloor,\qquad
 \sigma=\min_{n<B}v_p\bigl(p^N[X^n]Q^{-B}\bigr).
\]
The scalar formula and bounds already proved give
\begin{equation}\label{comp:scalar}
 t_B=B+\Delta-\sigma,\qquad
 0\le\sigma\le\Delta+\left\lfloor\frac{\Delta}{m-1}\right\rfloor
 \le2C.
\end{equation}
In particular, the relevant precision grows logarithmically with $B$.

\subsection{Recovering the first column without a large binomial}
\label{comp:first}
Set $C_0=v_p(U_N)$. The score at $N$ is $N-C_0$, whereas any $j<N-C_0$
has score at most $j$. Consequently the exact pair contact is determined by
\begin{equation}\label{comp:H}
 H=\max_{0\le a\le\min(N,C_0)}
 \left(N-a-v_p\binom{B+N-a-1}{N-a}\right).
\end{equation}
Legendre's formula computes all these valuations by integer divisions; no
binomial in this display is constructed. There are at most $C+1$ candidates.

For any positive precision $P$, write
\[
 Q=1+\frac{\alpha}{p}X^m+R(X),\qquad
 \alpha=p[X^m]Q\in\mathbb Z_p^\times.
\]
The ramified substitution $X=\pi Z$, $\pi^m=p$, gives
$Q(\pi Z)\equiv1+\overline\alpha Z^m\pmod\pi$. Thus $R(0)=0$ and every
nonzero coefficient of $R$ has strictly positive ramified weight:
\begin{equation}\label{comp:weight}
 m v_p([X^r]R)+r\ge1.
\end{equation}
Let $D_Q=m^2+m$ and define
$\rho_{\ell,r}=p^{\lfloor r/m\rfloor}[X^r]R^\ell$. They are integral, and
\begin{equation}\label{comp:powercut}
 v_p(\rho_{\ell,r})\ge
 \left\lceil\frac{\ell-(r\bmod m)}m\right\rceil.
\end{equation}
Indeed, weights add under multiplication, so every coefficient of $R^\ell$
has weight at least $\ell$; multiplying by $p^{\lfloor r/m\rfloor}$ leaves
the remainder $r\bmod m$ in \eqref{comp:powercut}. Since that remainder is
at most $m-1$, powers $\ell\ge mP$ make no contribution modulo $p^P$.
This is a termwise divisibility bound and is unaffected by cancellation.
The multiplication of degree-scaled coefficient arrays is integral: degrees
$r,s$ introduce the additional factor
\begin{equation}\label{comp:scaledproduct}
 p^{\lfloor(r+s)/m\rfloor-\lfloor r/m\rfloor-\lfloor s/m\rfloor},
\end{equation}
whose exponent is zero or one. This computes all needed $\rho_{\ell,r}$
modulo $p^P$, with $0\le\ell<mP$ and $0\le r\le D_Q\ell$.

The same ramified integrality gives
$v_p([X^n]Q^{-B})\ge-\lfloor n/m\rfloor$. Thus the normalized coefficient
$p^N[X^n]Q^{-B}$ has valuation at least $N-\lfloor n/m\rfloor$.
It is zero modulo $p^P$ whenever $n<m(N-P+1)$, so it suffices to retain
\begin{equation}\label{comp:firstwindow}
 \max\{0,m(N-P+1)\}\le n<B,
\end{equation}
at most $mP$ degrees. Expanding about $1+(\alpha/p)X^m$ gives, for each
retained $n$,
\begin{equation}\label{comp:firstsum}
 p^N[X^n]Q^{-B}
 =p^{N-\lfloor n/m\rfloor}
 \sum_{\substack{\ell,r,j\ge0\\r+mj=n}}
 (-1)^{\ell+j}U_\ell\rho_{\ell,r}\alpha^j
 \binom{B+\ell+j-1}{j}.
\end{equation}
Every displayed summand after scaling is integral, including the external
factor because $n<B$ implies $\lfloor n/m\rfloor\le N$.
Equation \eqref{comp:powercut} therefore permits the cutoff $\ell<mP$
without reducing the final precision. The retained $n$ lie within $mP$
degrees of $B$, and $r\le D_Q\ell<D_QmP$. Hence $j=(n-r)/m$ differs from
$N$ by a quantity bounded by a polynomial in $m,P$, even though $N$
itself can be very large.

The central binomial $W_0=\binom{B+N-1}{N}$ can have exponentially many bits
in the binary length of $B$. It is never formed. Remove its unit part
$W_{0,*}=W_0/p^{C_0}$ from the entire first column. For integers $x\ge0$ and
$x+s\ge0$, use the finite factorial quotient
\[
 \mathcal R(x,s)=\frac{(x+s)!}{x!}
 =\begin{cases}
 \prod_{i=1}^{s}(x+i),&s\ge0,\\
 \bigl(\prod_{i=0}^{-s-1}(x-i)\bigr)^{-1},&s<0.
 \end{cases}
\]
Then
\begin{equation}\label{comp:ratio}
 \frac{\binom{B+\ell+N+z-1}{N+z}}{W_{0,*}}
 =p^{C_0}
 \frac{\mathcal R(B+N-1,\ell+z)}
 {\mathcal R(N,z)\mathcal R(B-1,\ell)}.
\end{equation}
Every shift is short. Split every nonzero integer factor into its exact
$p$-power and unit part, and accumulate the signed valuations from the
complete ratio, including the prefactor $p^{C_0}$. Denote the resulting
total valuation by $e$. It is nonnegative because the left side of
\eqref{comp:ratio} is an integral binomial divided by a unit. Only after
all numerator and denominator contributions have been included is the
cutoff applied: the entire ratio is zero modulo $p^P$ if $e\ge P$;
otherwise multiply its unit residue by $p^e$. No individual factorial
or integer factor is discarded merely because its own valuation reaches
$P$. Only unit parts are inverted modulo $p^P$. The remaining outer
binomial $U_\ell$ has small lower index $\ell<mP$ and can be formed
directly. This evaluates the first column modulo $p^P$ up to one common
unit. In the implementation, the integral outer binomial has valuation
$e_U$; after the complete signed valuation $e$ has been computed, the
product may be discarded when $e+e_U\ge P$.
For example, a numerator valuation $2$ and denominator valuation $2$ give
total valuation $0$, not a term that vanishes modulo $p^2$. The targeted
checks in the companion exercise precisely this cancellation in both
factorial-ratio routines.

Initially take
\[
 P_1=\Delta+\left\lfloor\frac{\Delta}{m-1}\right\rfloor+1.
\]
By \eqref{comp:scalar}, the smallest valuation of a nonzero first-column
residue is exactly $\sigma$, and then $t_B$ is known. The same calculation
can subsequently be repeated at the precision required for the second
factor.

\subsection{Precision sufficient for all minors}\label{comp:precision}
Write
\[
 F(Y)=pf_0+Y^m+pg(Y),\quad f_0\in\mathbb Z_p^\times,\quad
 g(0)=0,\quad\deg g<m.
\]
Let $a_n=[Y^n]F(Y)^{-B}$, $K_0(Y)=\sum_{n<B}a_nY^n$, and recall the second
direction and its normalization
\[
 J=[u^{-B}(v^{-B}-K_0(u))]_{<B},\qquad\mathcal P=p^{2B}J.
\]
Put
\[
 \nu_0=B-\left\lfloor\frac{B+N}{m}\right\rfloor,\qquad
 s_0=B-H-\nu_0,
\]
so $p^{-\nu_0}\mathcal P$ is integral. Define the integral coefficient
vectors, indexed by $0\le n<B$,
\[
 A_n=p^N[X^n]Q^{-B},\qquad G_n=p^{-\nu_0}[X^n]\mathcal P.
\]
Choose $q$ with $v_p(A_q)=\sigma$, and write
$\mu=\min_{n<B}v_p(A_qG_n-G_qA_n)$, allowing $\mu=+\infty$.
The two-column formula is
\begin{equation}\label{comp:minoranswer}
 d_B=\max\{0,s_0+\sigma-\mu\}.
\end{equation}
Separate common unit factors in the two vectors do not change $\sigma$
or $\mu$: a pivot minor is multiplied by the product of those units.
The remaining issue is how far to compute. Knowing only that a minor is
zero modulo $p^P$ gives a lower bound on its valuation, not its exact
valuation. The next lemma explains why that lower bound suffices here.

\begin{lemma}[A sufficient precision]\label{comp:precisionlemma}
Let $A_m=m^2-m+4$ and
\[
 L_B=\max\left\{0,\left\lceil\frac B{m^2}\right\rceil-A_mC-(m+2)\right\}.
\]
The integral precision
\begin{equation}\label{comp:P}
 P=\sigma+\max\{0,s_0-L_B\}+1
 \le(m^2-m+7)C+m+3
\end{equation}
determines both exponents exactly from the two columns and their pivot
minors modulo $p^P$.
\end{lemma}
\begin{proof}
The bound becomes positive precisely when $B>m^2(A_m C+m+2)$.
Both cubic examples in Section~\ref{lit:cubic} lie below that threshold.
The lower bound in Theorem~\ref{low:main} gives $d_B\ge L_B$.
Always $P>\sigma$, so the first column has a nonzero residue of valuation
$\sigma$ and supplies a valid pivot. A nonzero minor modulo $p^P$ also
has its true valuation: adding a multiple of $p^P$ cannot change a
valuation below $P$. The only possible ambiguity is that all minors vanish.

If $L_B>0$, then $d_B>0$ and \eqref{comp:minoranswer} gives
\[
 \mu=s_0+\sigma-d_B\le s_0+\sigma-L_B<P.
\]
Thus some minor must be detected, and its minimum valuation determines
$d_B$. If $L_B=0$, the chosen precision instead satisfies
$P>s_0+\sigma$. All minors zero modulo $p^P$ then mean
$\mu\ge P>s_0+\sigma$, which forces $d_B=0$ in
\eqref{comp:minoranswer}. These two cases exhaust the ambiguity, including
$\mu=+\infty$.

For the size bound, use $s_0\le\lceil B/m^2\rceil+C$ and $\sigma\le2C$.
If $L_B>0$, subtraction bounds $s_0-L_B$ by $(A_m+1)C+m+2$.
If $L_B=0$, its defining inequality bounds $s_0$ by the same expression.
This proves \eqref{comp:P}. The terms of size $B/m^2$ have canceled;
that cancellation is what makes the required precision logarithmic in $B$
for fixed $p,m$.
\end{proof}

\subsection{A short second-column window}\label{comp:second}
Let
\[
 S_0(X)=X^m/p+g(X),\quad
 b_j=p^{2B+j}a_{B+j},\quad
 \phi(j)=B+j-\left\lfloor\frac{B+j}{m}\right\rfloor.
\]
The weighted reciprocal estimate gives $v_p(b_j)\ge\phi(j)$, where
$\phi(j+m)=\phi(j)+m-1$. The convergent tail identity established in the
lower-bound proof is
\begin{equation}\label{comp:tail}
 \mathcal P=\left[\sum_{j\ge0}b_j(f_0+S_0)^j\right]_{<B}.
\end{equation}
In degree $n$, the coefficient of $(f_0+S_0)^j$ has valuation at least
$-\lfloor n/m\rfloor$, independently of $j$. Together with
$v_p(b_j)\ge\phi(j)\to+\infty$, this makes the sum converge
coefficientwise. Thus substitution at the unit $f_0$ is justified by
$p$-adic convergence, not by the rules for arbitrary formal power series. Expanding the finite powers in \eqref{comp:tail}, set
\[
 P_i=\sum_{j\ge i}\binom ji f_0^{j-i}b_j,
 \qquad \zeta_{i,n}=p^{\lfloor n/m\rfloor}[X^n]S_0^i\in\mathbb Z_p.
\]
Here $S_0(0)=0$, so only $i\le n$ can contribute to a fixed coefficient.
There is also a lower support restriction: $\zeta_{i,n}=0$ when
$i<\lceil n/m\rceil$, because $\deg S_0^i\le mi$.
Since $\phi$ is nondecreasing, $v_p(P_i)\ge\phi(i)$. Every nonzero
contribution to $[X^n]\mathcal P$ therefore has valuation at least
\[
 \phi(i)-\lfloor n/m\rfloor
 \ge (1-1/m)(B+i)-n/m
 \ge B-B/m-n/m^2.
\]
The last inequality is exactly where the support bound $i\ge n/m$ is used.
It follows that
\begin{equation}\label{comp:secondprefix}
 v_p(G_n)\ge\left\lfloor\frac{B-1-n}{m^2}\right\rfloor.
\end{equation}
To justify the rounding, use
$\nu_0=\lceil B-B/m-(B-1)/m^2\rceil$ and
$\lceil x+y\rceil-\lceil x\rceil\ge\lfloor y\rfloor$.
Thus all degrees before
\begin{equation}\label{comp:d0}
 n_0=\max\{0,B-m^2P\}
\end{equation}
vanish modulo $p^P$. There are at most $m^2P$ retained degrees.

Define
\begin{equation}\label{comp:jmax}
 i_0=\lceil n_0/m\rceil,\qquad
 j_1=\max\{j\ge0:\phi(j)<\phi(N)+P\}.
\end{equation}
If $j>j_1$, then $\phi(j)\ge\phi(N)+P=\nu_0+N+P$.
Its contribution after translation, substitution and normalization in
degree $n<B$ has valuation at least
\[
 \phi(j)-\nu_0-\lfloor n/m\rfloor
 \ge P+N-\lfloor n/m\rfloor\ge P.
\]
Thus the discarded $j$-tail vanishes in every final coefficient, whether
or not its terms vanish in an earlier intermediate sum. Together with
the support bound, this restricts the work to $i_0\le i\le j\le j_1$.
Both endpoints differ from $N$ by $O(mP)$, so this interval has polynomial
length in $m,P$. More explicitly, $N-i_0\le mP$ whenever $i_0\le N$, and
$j_1-N\le m\lceil P/(m-1)\rceil$.

For every potentially contributing $i,n$, the external scaling exponent
\begin{equation}\label{comp:nonnegative}
 \phi(i)-\nu_0-\lfloor n/m\rfloor
\end{equation}
is nonnegative. Indeed, put $t=\lfloor n/m\rfloor\le N$. Exact support
requires $i\ge\lceil n/m\rceil\ge t$, and $\phi$ is nondecreasing, so
\[
 \phi(i)-\nu_0-t\ge\phi(t)-\nu_0-t
 =\left\lfloor\frac{B+N}{m}\right\rfloor
  -\left\lfloor\frac{B+t}{m}\right\rfloor\ge0.
\]
This is the reason modular arithmetic is safe after compression. An error
divisible by $p^P$ in a retained scaled coefficient is subsequently
multiplied only by integral quantities and nonnegative powers of $p$;
it remains divisible by $p^P$. The support restriction must therefore be
enforced before the external power in \eqref{comp:nonnegative} is formed.

To compute the remote reciprocals $a_{B+j}$, use the scaled coefficients
\[
 \gamma_{h,r}=p^{\lfloor r/m\rfloor}[X^r]g^h.
\]
Each monomial of $g$ has positive ramified weight, because its coefficient
is integral and its degree is positive. As in \eqref{comp:powercut}, all
scaled powers with $h\ge mP$ vanish modulo $p^P$, and
\eqref{comp:scaledproduct} computes the retained powers integrally.
The reciprocal expansion is
\[
 F(Y)^{-B}=(pf_0)^{-B}
 \sum_{h\ge0}(-1)^h U_h (g(Y)/f_0)^h
 \left(1+\frac{Y^m}{pf_0}\right)^{-B-h}.
\]
For $r+mt=n$, multiplication by $p^{B+\lfloor n/m\rfloor}f_0^B$
turns its summand into
\begin{equation}\label{comp:reciprocalterm}
 (-1)^{h+t}U_h\binom{B+h+t-1}{t}f_0^{-h-t}\gamma_{h,r}.
\end{equation}
All terms are integral, and $h<mP$ suffices. Set
\[
 J_0=\left\lfloor\frac{B+N}{m}\right\rfloor,\qquad
 W_1=\binom{B+J_0-1}{J_0},\qquad W_{1,*}=W_1/p^{v_p(W_1)}.
\]
For requested degrees $n=B+j$ with $i_0\le j\le j_1$, all relevant
$t=J_0+z$ have short shifts $z$. Dividing
\eqref{comp:reciprocalterm} by the common unit $W_{1,*}$, evaluate its
large binomial through the counterpart of \eqref{comp:ratio}:
\begin{equation}\label{comp:ratiosecond}
 \frac{\binom{B+h+J_0+z-1}{J_0+z}}{W_{1,*}}
 =p^{v_p(W_1)}
 \frac{\mathcal R(B+J_0-1,h+z)}
 {\mathcal R(J_0,z)\mathcal R(B-1,h)}.
\end{equation}
Here too, the cutoff is applied to the total signed valuation of the
complete ratio, including $v_p(W_1)$ and all numerator and denominator
contributions. The ratio is set to zero modulo $p^P$ only when that
final valuation is at least $P$; individual factorial factors are not
truncated before cancellation of their powers of $p$. The routine
\texttt{reciprocal\_window} computes this signed total before its
precision comparison, just as the first-column routine does for
\eqref{comp:ratio}.
This constructs
\[
 \widehat a_n=\frac{p^{B+\lfloor n/m\rfloor}f_0^Ba_n}{W_{1,*}}
 \pmod{p^P}
\]
without constructing either central binomial.

For each $i_0\le i\le j_1$ form the finite translated sum
\[
 \pi_i=\sum_{j=i}^{j_1}\binom ji f_0^{j-i}
 p^{\phi(j)-\phi(i)}\widehat a_{B+j}\pmod{p^P}.
\]
The exponents $\phi(j)-\phi(i)$ are nonnegative. Thus each retained
$\pi_i$ can be computed modulo $p^P$ from the available residues.
It is a truncated intermediate: the omitted $j$-tail need not vanish at
this intermediate normalization. The preceding final-coefficient estimate
justifies omitting it. The substitution formula
\[
 S_0^i=\sum_{h=0}^i\binom ih(X^m/p)^{i-h}g^h
\]
computes $\zeta_{i,n}$ using $h<mP$: when $n=m(i-h)+r$, the contribution
to $\zeta_{i,n}$ is $\binom ih\gamma_{h,r}$. The resulting vector is
\begin{equation}\label{comp:secondformula}
 \widehat G_n=
 \sum_{i=\max\{i_0,\lceil n/m\rceil\}}^{j_1}
 p^{\phi(i)-\nu_0-\lfloor n/m\rfloor}\pi_i\zeta_{i,n}
 \pmod{p^P},\qquad n_0\le n<B.
\end{equation}
The lower limit uses the exact support condition
$\zeta_{i,n}=0$ for $i<\lceil n/m\rceil$, since $\deg S_0^i\le mi$;
an empty sum means zero. These terms are omitted before any external
power of $p$ is evaluated, so \eqref{comp:nonnegative} applies to every
summand actually formed. The result equals $G_n$ divided by the one
common unit $f_0^{-B}W_{1,*}$.

The supplied \texttt{general\_two\_factor.py} already implements this
restriction by enumerating supported degrees in \texttt{second\_window}.
For $0\le h\le i$ it forms only $d=m(i-h)+r$ with
$r\le\deg(g^h)\le(m-1)h$, hence $d\le mi$. The retained-degree test
precedes the external exponent and its power. For the Table~\ref{tab:examples}
case $p=101$, $F=X^2+202X+101$, $B=40$, the unsupported pair
$(i,n)=(10,39)$ would give exponent $25-11-19=-5$, but
$\deg S_0^{10}=20$ and that pair is never generated. The companion
supplement includes a trace of the original code's order of operations.
No generating-code change was needed for this correction.

The restrictions have separate roles. Equation \eqref{comp:secondprefix}
removes the initial coefficient interval; \eqref{comp:jmax} removes the
remote reciprocal tail; \eqref{comp:powercut} and its $g$-analogue remove
high expansion powers; and exact degree support precedes the
nonnegative scaling in \eqref{comp:nonnegative}. Each omission is justified
before taking minima, so cancellation among retained terms does not
invalidate the compression.

To finish, recompute the first column at the precision
\eqref{comp:P}. Its window \eqref{comp:firstwindow} lies inside the common
window \eqref{comp:d0}, since $B-m^2P\le m(N-P+1)$; its missing entries
in the common window are zero residues, not unevaluated unknowns.
Choose a pivot of valuation $\sigma$ and form its minors with the second
column. Degrees outside the common window give zero minors modulo $p^P$
because both columns are integral and their omitted entries vanish modulo
$p^P$. A nonzero minimum is read exactly; if every minor vanishes,
Lemma~\ref{comp:precisionlemma} gives $d_B=0$. Together with
\eqref{comp:scalar}, this proves correctness of the algorithm.

\subsection{Bit complexity and the input model}\label{comp:bits}
Let $L$ be the total input bit length, counting the numerator and
denominator of every rational coefficient as well as $p$ and $B$.
Dense encoding gives $m,\log_2p,\log_2(B+1)=O(L)$.
Formula \eqref{comp:P} gives $P=O(L^3)$, so the modulus $p^P$ has
polynomial bit length. The running-time claim counts bit operations,
including the cost of multiplication and division of these integers;
it does not treat a large integer as a unit-cost object.

For completeness, polynomial preparation has polynomial coefficient
height even when $m$ varies. Let $D_0$ be the least common multiple of the
input denominators and write $F=A/D_0$ with $A\in\mathbb Z[X]$.
The bit lengths of $D_0$ and the coefficients of $A$ are $O(L)$, and
\[
 F(F(X))=D_0^{-(m+1)}\sum_{j=0}^{m}A_jA(X)^jD_0^{m-j}.
\]
The coefficient $\ell^1$ norm bounds those of $A^j$ by
$\|A\|_1^j$. For $j\le m$, all coefficient bit lengths are therefore
$O(m(L+\log(m+1)))$. Forming $uv$ and dividing by its nonzero constant
term preserve polynomial height. Exact rational polynomial composition
and multiplication thus have polynomial cost; no unchecked coefficient
height assumption is hidden in the normalization of $Q$.

Equation~\eqref{comp:P} bounds the number of base-$p$ digits retained.
A residue thus needs at most $P\lceil\log_2 p\rceil$ bits. The following
loop bounds give polynomial dependence without specifying an optimal
running-time exponent. The first power table has
$mP$ powers of degree at most $(m^2+m)mP$ and a window of at most $mP$
coefficients. The second table has $mP$ powers of degree at most
$(m-1)mP$, a translation interval of length $O(mP)$, and a window of at
most $m^2P$ coefficients. Every factorial shift has length polynomial in
$m,P$, with anchors of bit length $O(\log(B+1)+\log(mP))$. The search
\eqref{comp:H} uses at most $C+1$ valuation calculations. Every loop has a bound polynomial in $m,P$; no range is bounded only by
$B$ or $p$.

Every directly constructed binomial has a lower or complementary lower
index polynomially bounded in $m,P$ and upper argument at most $B$ plus
such a bound. Its integer bit length is polynomial in $L$. All binomials
with a lower index comparable to $B$ are replaced by Legendre valuations
and short factorial shifts. Unit inversion modulo $p^P$, multiplication,
exact division, and binary modular exponentiation have polynomial bit
cost. Exponents comparable to $B$ have only $O(\log(B+1))$ bits, and
stripping $p$-powers from a nonzero shift factor takes at most its bit
length in division steps. These bounds prove Theorem~\ref{comp:main}.

The theorem does not cover sparse encodings with exponentially large
degree, arbitrary nonrational $p$-adic coefficient oracles, a variable
number of iterates, or the output of a length-$B$ interpolant. It makes no
claim that the present direct implementation is practically efficient
uniformly in large $m$. The rational length-$B$ and full CRT calculations
in the reproducibility supplement are independent bounded verifiers;
they do not enter the generating algorithm or its complexity estimate.

\section{The cubic and its powered-cyclotomic interpretation}
\label{lit:cubic}

Set \(p=3\) and \(F(X)=X^3-3X^2+3\). The tower admits an exact
cyclotomic description, including descent of the constant conditions.
We give the proof because an identity of roots or of resultants alone
would not establish the required identification of groups.

\begin{proposition}[Constant descent through the real cyclotomic coordinate]
\label{lit:bridge}
Let \(q_0=X\), \(q_{j+1}=F(q_j)\). For every \(j\geq0\),
\[
 z^{3^j}q_j(1+z+z^{-1})=\Phi_{3^{j+1}}(z).
\]
For a commutative coefficient ring \(K\), any finite list of indices
\(j_i\), and positive integers \(B_i\), substitution
\(X=1+z+z^{-1}\) preserves both pairwise compatibility and simultaneous
liftability of constant tuples for the ideals \((q_{j_i}^{B_i})\) in
\(K[X]\).
The corresponding ideals on the cyclotomic side are
\((\Phi_{3^{j_i+1}}^{B_i})\) in \(K[z]\).
In particular, the group for the cubic in \(\mathbb Z_3[[X]]\) is
canonically the constant-compatible obstruction for
\(\Phi_3^B,\Phi_9^B,\Phi_{27}^B\) over \(\mathbb Z_3[z]\).
\end{proposition}

\begin{proof}
Define \(C_0(T)=2\), \(C_1(T)=T\), and
\(C_{n+1}(T)=TC_n(T)-C_{n-1}(T)\). Induction gives
\(C_n(z+z^{-1})=z^n+z^{-n}\). The substitution
\(T\mapsto z+z^{-1}\) is injective, since the coefficient of \(z^d\)
in the image of a polynomial of degree \(d\) is its leading coefficient.
Hence \(C_a\circ C_b=C_{ab}\). Since
\(F(U)=1+C_3(U-1)\), induction gives
\(q_j(X)=1+C_{3^j}(X-1)\), proving the displayed identity.

Write \(A=K[X]\) and \(D=K[z,z^{-1}]\). There is an isomorphism
\[
 D\simeq A[Z]/(Z^2-(X-1)Z+1).
\]
Indeed, \(Z\) is invertible in the right-hand ring, with inverse
\(X-1-Z\). Thus \(D=A\oplus zA\) as an \(A\)-module.
The \(A\)-linear projection \(a+zb\mapsto a\) fixes all constants.
The polynomial identity identifies each extended ideal with its
cyclotomic ideal, because the monomial factor is a unit in \(D\).
Extension gives forward liftability; applying the projection to a lift
gives reverse liftability. Applying it to a sum of two extended ideals
gives the same conclusion for pairwise compatibility.

The product \(P(z)\) of the powered cyclotomic factors has constant
term one. If \(P=1+zH\), then \(-H\) represents \(z^{-1}\) modulo
\(P\). Every Laurent polynomial therefore has an ordinary polynomial
representative without changing any component congruence.
Finally, each \(q_j\) is monic and reduces to \(X^{3^j}\) modulo~3.
Distinguished division by the product of the \(q_j^{B_j}\) replaces
a formal simultaneous lift by a polynomial one. Uniqueness of division
by each distinguished factor shows that the resulting polynomial
congruences hold in \(\mathbb Z_3[X]\) itself. This proves the final claim.
\end{proof}

The ambient full CRT groups have a substantially different scale.
At a root of \(\Phi_{3^a}\), the polynomial \(\Phi_{3^b}\), \(a<b\),
has value~3. The three absolute pair resultants are consequently
\(3^2,3^2,3^6\). The resultant determinant formula
\cite[Theorem~A.3]{MS2015} gives full cyclotomic CRT index
\(3^{10B^2}\). The rank-two free extension in the proof duplicates
the full real-coordinate CRT module, giving index \(3^{5B^2}\) there.
The constant obstruction is unchanged by that extension, and
\(\log_3|G^F_{3,B}|=(10/9)B+O(\log B)\). Thus full determinant data
must not be substituted for the two constant invariant exponents.

\subsection{Exact examples and the scope of the application}
\label{lit:examples}

The independent rational checks in the supplement give
\[
 (d_{43},t_{43})=(6,42),\qquad
 (d_{124},t_{124})=(14,125).
\]
They disprove the proposed equality \(t_B=B\) in both directions.
Coefficient-uniform bounds do not imply coefficient-independent exact
invariants: at \(p=3\), \(m=2\), \(B=2\), the polynomials
\(X^2+3\) and \(X^2+3X+3\) give, respectively,
\((d_B,t_B)=(0,2)\) and \((1,2)\).

The motivation comes from local interpolation in the setting discussed
by Kadlec \cite{Kadlec2026}. No consequence for RH or Dirichlet GRH is
proved here. Such an application would require an identification of the
actual upstream lattice obstruction, compatible lifts through its lattice
maps and Frobenius/Gamma actions, and propagation of the resulting loss
to the analytic estimate. The examples above refute an experimental
simplification of this model; they do not contradict a matched upstream
lemma.

\section{Scope, further extensions, and assurance}\label{sec:reproducibility}

\subsection{Research standard, status and verification}

The author's own published research and verification protocol is the
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2~\cite{BarritzAIMR}.
Its organization and readability companion~\cite{BarritzReadability}
guided this revision. The protocol records how claims are supported and
examined; its name does not certify the mathematics.

The general two-column description and growth bounds
(Theorems~\ref{alg:jet} and~\ref{intro:growth}), the exact-computation
and complexity claims (Theorems~\ref{intro:algorithm} and~\ref{comp:main}),
and the general cyclotomic identification (Proposition~\ref{lit:bridge})
are candidate results. Their supporting lemmas have the same assurance
status. The written arguments in Sections~\ref{alg:sec-contacts}--\ref{comp:section}
and~\ref{lit:cubic} are their substantive support. The finite checks below
establish the stated coefficient, congruence and certificate identities
in their checked cases; they do not verify all the general arguments.
No proof-assistant formalization or qualified-human examination of those
arguments is documented. To treat the universal claims as established
would require verification covering every essential step, by suitable
mechanical checks, qualified human examination, or a combination of them.

AI systems contributed materially to proof development, programs,
validation design, mathematical review, literature comparison and
exposition. ChatGPT and Claude separately reviewed the pre-release manuscript.
Both examined the scalar-elimination and complexity arguments. Claude
also reported agreement on 8,380 comparisons from the definitions,
including 238 cases with positive $L_B$. The author directed the investigation and editorial revision.
No human mathematical examination, including a qualified human reading
without prior briefing, is documented. AI review is an assessment of the
arguments and artifacts, not evidence of human understanding.

The computational supplement is \texttt{Gluing-support-v1.zip}. Its
\texttt{VERIFICATION.txt} gives the claim-by-claim verification scope,
the exact R2 edition examined by the exposition reviewer, and the
distinction between inherited checks and subsequent replays.

\subsection{Exact checks and reproduction}

From the extracted supplement root, run these commands with Python 3.11
or later, the standard library, and assertions enabled:
\begin{verbatim}
python code/replay.py
python code/check_revision_R1.py
python code/check_lower_bound.py
python code/check_gpt_findings.py
\end{verbatim}
The first replay passed 16 checks, including 534 rational coefficient
comparisons and 267 pivot-minor comparisons. The second passed four
targeted groups, including the support and signed-valuation checks
for Section~6. The third replay compares full rational columns and minors
in three further cases where $L_B>0$, including a cubic with $C=1$.
The fourth tests the certificate checker and large-input interfaces.
Table~\ref{tab:examples} gives selected inputs.

\begin{table}[htbp]
\centering
\caption{Selected exact comparisons. The last column counts initial
degrees omitted by the compressed calculation and checked independently.}
\label{tab:examples}
\begin{tabular}{@{}rlrrr@{}}
\toprule
$p$ & $F(X)$ & $B$ & $(d_B,t_B)$ & Omitted \\
\midrule
3 & $X^3-3X^2+3$ & 43 & $(6,42)$ & 0 \\
3 & $X^3-3X^2+3$ & 124 & $(14,125)$ & 0 \\
3 & $X^3+\tfrac34X+\tfrac32$ & 24 & $(4,24)$ & 0 \\
5 & $X^3+5X^2+10X+10$ & 31 & $(3,31)$ & 0 \\
101 & $X^2+202X+101$ & 40 & $(10,40)$ & 20 \\
3 & $X^2+3$ & 2 & $(0,2)$ & 0 \\
3 & $X^2+3X+3$ & 2 & $(1,2)$ & 0 \\
\bottomrule
\end{tabular}
\end{table}

The comparisons have three different scopes. First, a differential
recurrence and ordinary rational polynomial operations construct all
$B$ coefficients of the two columns. This uses none of the generating
algorithm's short windows or centered factorial ratios, and includes
the omitted coefficients. It still depends on the proved two-column
reduction. Second, five small cases construct the full rational CRT
idempotents by polynomial Euclid and determine the pair contacts and
compatible-basis interpolants separately; these test the reduction
itself in their finite cases. Third, an independent integer-only verifier
reconstructs and checks the complete $13B$-row interpolants for the two
cubic examples, checks their six congruences and pair-inverse
certificates, and calculates the determinantal divisors. These
verifications do not call the compressed generator.

An additional interface check passes an actual 5,001-digit coefficient
through the command line and JSON output. This checks the absence of a
decimal-conversion limit in the interface, rather than supplying evidence
for a general bit-complexity theorem.

\subsection{Scope and further questions}

The claims concern compatible constant data on the fixed three-term
tower $X,F(X),F(F(X))$. They do not classify arbitrary polynomial-residue
CRT quotients or a variable number of iterates. The algorithm uses the
dense rational binary-input model of Section~\ref{comp:section} and
returns two exponents. The length-$B$ rational and full CRT verifiers
are bounded checks and play no part in its polynomial-time claim.

Finer fluctuation classifications, optimal error terms, unequal
powers, and the complete invariant
factors for growing chains remain separate questions. The main proofs
use none of these unresolved refinements. The cyclotomic application
provides an interpretation and exact examples; no consequence for RH
or GRH is claimed. The literature comparison remains bounded by its
recorded sources and is not an exhaustive originality assessment.

\subsection{Reuse and corrections}
Original text, software and data are offered under CC0 1.0.
Cited third-party material retains its applicable rights.
Please report corrections at \url{https://tally.so/r/XxVr7O},
identifying the edition and the affected statement. Released editions
will be preserved and substantive corrections linked to the affected version.


\begin{thebibliography}{9}
\bibitem{Kadlec2026}
R. Kadlec,
\emph{Five-Checker Machine-Verified Results on Alp\"oge's Riemann
Hypothesis Architecture: Sphere-Free Behrend Sets, Positive L-Function
Windows, Sub-Polynomial Barriers, and Structural Decompression},
version 1.1.0, 26 November 2026, Section 2.
\url{https://doi.org/10.5281/zenodo.24558569}.

\bibitem{LLLS}
Z. Liu, X. Li, W. Liu and M. Sha,
\emph{Three integers arising from B\'ezout's identity and resultants of integer polynomials},
arXiv:2506.10838v2, 15 April 2026.
\url{https://arxiv.org/abs/2506.10838v2}.

\bibitem{NW2024}
V. Noferini and G. Williams,
Smith forms of matrices in Companion Rings, with group theoretic and
topological applications,
\emph{Linear Algebra and its Applications} \textbf{708} (2025), 372--404.
\url{https://doi.org/10.1016/j.laa.2024.12.003}.
Theorem numbering follows arXiv:2408.08662v1, 16 August 2024:
\url{https://arxiv.org/abs/2408.08662v1}.

\bibitem{NW2026}
V. Noferini and G. Williams,
\emph{Invariant factors from products of cyclotomic polynomials, with
applications}, arXiv:2610.19205v1, submitted 13 October 2026
(PDF title page dated 15 October 2026).
\url{https://arxiv.org/abs/2610.19205v1}.

\bibitem{MS2015}
K. Mahatab and K. Sampath,
\emph{Chinese Remainder Theorem for Cyclotomic Polynomials in
$\mathbb Z[X]$}, arXiv:1401.7696v3, 17 April 2015.
\url{https://arxiv.org/abs/1401.7696v3}.

\bibitem{Maszczyk2009}
T. Maszczyk,
\emph{Distributive lattices and cohomology}, arXiv:0811.3997v2,
revised 2 November 2009.
\url{https://arxiv.org/abs/0811.3997v2}.
\bibitem{BarritzAIMR}
R. Barritz,
\emph{AI Assisted Mathematical Research Public Release Standard},
version 2.6, editorial edition 2, 2026.
\url{https://doi.org/10.5281/zenodo.23844700}.

\bibitem{BarritzReadability}
R. Barritz,
\emph{Organization and readability of mathematical papers prepared with AI},
version 1, 31 October 2026.
\url{https://doi.org/10.5281/zenodo.23844043}.

\end{thebibliography}
\end{document}